\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,color,hyperref}
\definecolor{ink}{rgb}{0.05,0.24,0.45}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={The Exact Complexity of Global Controllability for Polynomial Systems with Two Fixed Input Values}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{construction}[theorem]{Construction}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ee}{\mathrm e}
\newcommand{\Z}{\mathbb Z}
\newcommand{\GC}{\mathsf{GC}}
\newcommand{\Tot}{\mathsf{Tot}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\mathrm d}
\newcommand{\cL}{\mathcal L}
\title[Global controllability with two fixed input values]{The Exact Complexity of Global Controllability for Polynomial Systems with Two Fixed Input Values}
\date{}
\begin{document}
\begin{abstract}
Suppose the input to a polynomial control system can take only the
two values $-1$ and $+1$. We may choose the order of the inputs and
how long to hold each one, but we may switch only finitely many times.
Given the system, can we decide whether every initial state can be
steered exactly to every target, with no prescribed arrival time?
For systems with rational coefficients this problem is
$\Pi^0_2$-complete, and its complement is $\Sigma^0_2$-complete,
under computable many-one reductions. This remains true in fixed
dimension for systems with integer quadratic drift, one additive
input, and just one varying coefficient. In the family that proves
hardness, the input pair $\{-C,+C\}$ suffices for every $C>1$.
Below $C=1$, even measurable inputs in $[-C,C]$ do not suffice.
At the threshold $C=1$, global controllability holds exactly when
the encoded program halts on every input.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:main}
A scalar input restricted to $-1$ and $+1$ selects between
two vector fields. Starting at $P$, we may follow either field,
switch finitely often and stop at a time of our choice.
Can we reach $Q$ exactly for every ordered pair $(P,Q)$?
For polynomial systems we prove that this problem is equivalent
under computable many-one reductions to deciding whether a
program halts on every input.

We consider systems
\begin{equation}\label{eq:system}
       \dot X=f(X,U),\qquad X\in\R^n,\quad U\in\R,\quad
       f\in\Q[X,U]^n .
\end{equation}
A code gives $n\ge1$ and a finite list of monomials with
rational coefficients. To compare different amplitudes,
for $C>0$ let $\GC_C(f)$ mean
\begin{equation}\label{eq:gc}
 \forall P,Q\in\R^n\ \exists \ell\in\N\
 \exists \sigma\in\{-1,1\}^\ell\
 \exists t\in(0,\infty)^\ell
 \quad P\xrightarrow{(C\sigma_i,t_i)_{i=1}^\ell}Q .
\end{equation}
The arrow requires an absolutely continuous solution on
$[0,\sum_i t_i]$ satisfying \eqref{eq:system} almost everywhere
with the indicated successive constant inputs. The empty word
leaves the state fixed. The decision problem fixes $C=1$
before the system is given.

A set of codes is $\Pi^0_2$ if its membership test has the form
$\forall i\,\exists j\,R(e,i,j)$ over natural numbers with
$R$ decidable. Complements give $\Sigma^0_2$. Completeness means
membership and hardness under total computable many-one
reductions. Fix a standard effective numbering of programs.
Write $\Tot$ for the indices of programs halting on all
natural number inputs and $\kappa_e$ for the $(e+1)$st prime,
starting at $e=0$.

We determine the successful amplitudes for a family in which
only one coefficient varies.

\begin{theorem}\label{th:main}
For \eqref{eq:system} with the fixed input set $\{-1,1\}$,
global controllability is $\Pi^0_2$-complete and its failure
is $\Sigma^0_2$-complete. Both conclusions hold on a single
decidable family in a fixed dimension $n$, of the form
\begin{equation}\label{eq:family}
       f_e(X,U)=g_*(X)+\kappa_e^2 X_{i_1}X_{i_2}e_{i_3}+e_n U ,
\end{equation}
where $e_j$ is the $j$th coordinate vector. The distinct
indices $i_1,i_2,i_3<n$ and $g_*\in\Z[X]^n$ are fixed,
with $\deg g_*\le2$, $g_*(0)=0$ and the indicated quadratic
coefficient zero in $g_*$. Every member has complete solutions
in both time directions for locally essentially bounded
measurable inputs. For every $e$,
\begin{equation}\label{eq:answer}
 \{C>0:\GC_C(f_e)\}=
 \begin{cases}
 [1,\infty),&e\in\Tot,\\
 (1,\infty),&e\notin\Tot .
 \end{cases}
\end{equation}
For each excluded $C$ there is a closed set strictly
contained in $\R^n$, with zero in its interior, that is
forward invariant even for measurable inputs in $[-C,C]$.
\end{theorem}

The values $-2$ and $+2$ suffice for every member of
\eqref{eq:family}. Thus all members are controllable with
unrestricted amplitudes. The infimum in \eqref{eq:answer}
is always $1$, yet deciding whether it is attained with
$-1$ and $+1$ is $\Pi^0_2$-complete.

\subsection{Exact steering with two input values}
For the rotation system $\dot R=(A+UB)R$ on $\mathrm{SO}(3)$,
any prescribed $C>0$ suffices if $A,B\in\mathfrak{so}(3)$
are linearly independent. Indeed, $A-CB$ and $A+CB$ are then
independent. D'Alessandro \cite[preprint, \S1, (2)--(3), and \S\S3--4]{DA}
factors any rotation $R_1R_0^{-1}$ into a finite product of
exponentials of these generators. By periodicity one may take all
durations positive, so finitely many switches between $-C$
and $+C$ suffice to steer $R_0$ to $R_1$.

In Brunovsk\'y and Lobry \cite[pp.~96--99, Proposition~I-2]{BL},
the amplitude may depend on the target set. They add a bounded
continuous term $h(t,X,U)$ locally Lipschitz in $X$ to a
controllable linear system with continuous coefficients and one
input on $[0,T]$. For each compact $K\subset\R^n$ one can
choose $C>0$ so that every point of $K$ is reachable from
zero at time $T$ by finite switching between $-C$ and $+C$.
In \eqref{eq:gc} a single amplitude must serve all pairs
in $\R^n$, and the arrival time may depend on the pair.

\subsection{Decision problems for exact steering}
Given matrices $A_1,\ldots,A_k$ and vectors $x,y$, all with
real algebraic entries, can a finite product of
factors $\exp(t A_i)$ send $x$ to $y$? The index $i$ and
time $t\ge0$ may vary from factor to factor. Ouaknine, Pouly,
Sousa-Pinto and Worrell \cite[Definition~1.4 and Theorem~6.1]{OPSW}
prove this problem undecidable. Each flow fixes zero, so no
such list gives global controllability on $\R^n$.

In discrete time Blondel and Tsitsiklis
\cite[\S3, Theorem~2, pp.~485--486]{BT} prove that both
reachability for a given rational pair and controllability
to zero from all states are undecidable. In their sign systems
$x_{j+1}=A_{\operatorname{sgn}(c^\top x_j)}x_j+b u_j$,
the state selects the matrix and $u_j$ is a real scalar.

Sontag \cite[\S\S2--3]{So} conjectured undecidability and
recursive enumerability for global controllability of polynomial
systems on nonsingular algebraic sets with inputs in $\R^m$.
On Euclidean space Liu and Shevchenko
\cite[\S2.1, Theorem~6.2 and Corollary~6.3]{LS} prove
$\Pi^0_1$-hardness for finite piecewise constant controls of
unrestricted amplitude, even with a constant input matrix.
Here $\Pi^0_1$ consists of complements of recursively enumerable
sets. The lower bound implies undecidability and rules out
recursive enumerability.

Their proof already gives $\Pi^0_1$-hardness with a fixed
finite alphabet in the nonadditive case. Fix $N$ sufficiently
large and $d\ge3$ odd. For a rational homogeneous polynomial
field $F$ of degree $d$ on $\R^N$, their system $\Sigma_F$
on $\R^{N+1}$ is globally controllable exactly when the origin
of $\dot x=F(x)$ fails to be globally asymptotically stable
\cite[(3.6) and Theorem~4.1]{LS}.
When $\Sigma_F$ is controllable, the construction in
\cite[\S4.3]{LS} uses only the $2N+2$ standard basis vectors,
as noted in \cite[\S1.2, p.~4]{Lu}. The number of pieces is
separately bounded by $2N+2$. In the other case a nonempty
proper set is forward invariant under all locally essentially
bounded measurable inputs. Thus the $\Pi^0_1$-completeness
for the family indexed by $F$ \cite[end of \S6]{LS} persists
with this alphabet. Assigning distinct integer labels to the
$2N+2$ fields and interpolating over $\Q$ gives a scalar
input with the same number of choices.

The system $\Sigma_F$ is homogeneous of degree two in the
vector input \cite[(3.6)]{LS}. Scaling the vectors by $C>0$
and durations by $C^{-2}$ preserves each transfer
\cite[\S1.2, pp.~3--4]{Lu}. In the additive extension
\cite[proof of Theorem~5.1(ii)]{LS}, the old input becomes
a state $z$ with $\dot z=u$. The ramps $u=-z^0/\epsilon$ and
$u=z^1/\epsilon'$ for arbitrary endpoints have no common bound.

Lu \cite[Definition~1.1, Theorem~1.3 and Proposition~5.2]{Lu}
answers the question of exact complexity in \cite[\S7]{LS} for
finite words with no common amplitude bound. Global controllability
and steering in every prescribed positive time are both
$\Pi^0_2$-complete, even in fixed dimension with integer
quadratic drift and one additive input. Rational amplitudes
suffice.

With two fixed values, both fields are locally bounded, so
leaving a small ball takes positive time. This rules out
steering in every prescribed positive time. Even the free-time
argument in \cite[Appendix~A.3, Step~1]{Lu} uses
$v_*=a/\delta$ in $\dot\alpha=v_*$ to change $\alpha$ by $a$
while other displacements vanish as $\delta\downarrow0$.
Under $|v_*|\le C$ the change takes at least $|a|/C$ units
of time.

\subsection{The critical amplitude}
Theorem~\ref{th:main} retains the free-time classification
with the two values fixed before the system is given. In
\eqref{eq:family} we have $f_e(X,1)-f_e(X,-1)=2e_n$.
Only one coefficient of the integer quadratic drift varies,
and it determines whether the infimum $1$ in
\eqref{eq:answer} is attained.
As in \cite[\S\S2.2 and~3.1--3.3]{Lu}, we encode halting on
initial segments by integer solutions and use rotating planes
to detect proximity to a scaled lattice.

For each $j\in\N$ such that program $e$ halts on $0,\ldots,j-1$
and each integer $m\ge j^2+1$, consider $j+(C-1)m$. At $C=1$
these numbers are unbounded above exactly when $e\in\Tot$.
For $C>1$ take $j=0$ and let $m$ grow. For $C<1$ the quadratic
lower bound on $m$ gives a finite supremum.

One list of Diophantine equations represents the triples
$(m,m-j,\kappa_e)$ for all programs
\cite[Definition~6.1 and Theorem~6.4]{DPRM}. For the positive
integer formulation see \cite[Basic Theorem, p.~3]{Mat}.
We select $e$ by a rotation frequency $\kappa_e$ whose square
enters just one coefficient. When the supremum is finite,
damping gives a forward invariant sublevel set of a height
function $V$.

When the supremum is infinite, we first allow $U\in[-C,C]$.
Small pulses in a periodic linear system let us prescribe
auxiliary velocities and maintain them over long intervals
without exceeding the input bound. At a selected integer
solution we arrange that $V'=-V+2\pi[j+(\mu-1)m]-1$ in
rescaled time with $U=\mu$, as in \eqref{eq:hold}--\eqref{eq:gain}.
Choosing $j,m$ first and then $\mu$ just below $C$, we raise
$V$ above a compact interval of target values. We then
lower $V$ while adjusting the planar states.

\subsection{From approximation to exact steering}
In \eqref{eq:family} each velocity for $|U|\le C$ is a
convex combination of $f_e(X,-C)$ and $f_e(X,C)$. Switching
to match cell averages approximates a trajectory uniformly
as the grid is refined.
The number of switches may diverge, so the argument places
the endpoint only in the closure of the set reached by finite
words. Krener \cite[\S3, Example~6, pp.~50--51]{Kr} records
Lobry's variant of Filippov's example. The input $1/2$ steers
$(0,0,0)$ to $(1,1,0)$, but switching between $0$ and $1$
cannot do so.

For $\dot x=M(t)x$ on $\R^n\setminus\{0\}$, Cannarsa and
Sigalotti \cite[\S1, Theorem~1]{CS} prove that density from
\emph{every} initial state implies exact controllability. Here
$M$ is piecewise constant in any given set of real matrices.

In \eqref{eq:family}, allowing all measurable $U\in[-C,C]$
leaves global controllability unchanged. All words remain
admissible, and at each excluded amplitude Theorem~\ref{th:main}
gives a nonempty proper set forward invariant under all these
inputs. In \eqref{eq:system}, nonlinear dependence on $U$ can
put intermediate velocities outside the segment joining
$f(X,-C)$ to $f(X,C)$.

Brunovsk\'y and Lobry \cite[Lemma~I-1, p.~95, and p.~97]{BL}
used Brouwer's theorem to correct small continuous perturbations
of the identity and matched cell integrals by switching between
opposite values. For smooth complete systems
$\dot X=\sum_i v_i F_i(X)$ of full Lie rank everywhere with
$v$ in the standard simplex, they obtained finite vertex
switching near each interior point of the free-time reachable
set, with positive durations depending smoothly on the target
\cite[pp.~101--103, Lemma~II-5]{BL}.

Agrachev and Sarychev \cite[\S6.3, Proposition~6.4 of
the authors' version]{AS}
consider $L^1$-continuous families on compact parameter sets.
They replace controls taking values in the convex hull of a
finite set by piecewise constant controls in the set itself,
with continuous durations and uniformly close time integrals.
Proposition~6.5 applies this to solid controllability of the
reduced system.

For the successful amplitudes in \eqref{eq:answer}, we fix
the initial state and vary $Y$ in $K=Q+[-1,1]^n$.
In Section~\ref{sec:steer} we construct an $L^1$-continuous
family of $[-C,C]$-valued controls of common duration with
endpoints uniformly close to $Y$ in \emph{all} coordinates.
On one grid the fraction of each cell spent at $+C$ varies
continuously with $Y$.
By additivity, matching cell averages on a sufficiently fine
grid gives a continuous endpoint map $A$ with
$\sup_{Y\in K}\norm{A(Y)-Y}_\infty<1$.
Thus $Y\mapsto Q+Y-A(Y)$ maps $K$ into itself. At a fixed
point given by Brouwer's theorem, $A(Y)=Q$, so a finite word
reaches $Q$ exactly.

\noindent\textbf{Organization.}
Section~\ref{sec:upper} adapts the finite covers and Euler
estimates of \cite[\S4]{Lu}. We vary only the durations for
each sign sequence and check polynomial inequalities on rational
grids. Section~\ref{sec:height} proves the obstruction.
Section~\ref{sec:driver} constructs the periodic actuator.
Section~\ref{sec:quadratic} adapts the changes of height in
\cite[Appendix~A.2]{Lu} to obtain a quadratic drift without
adding inputs. Section~\ref{sec:steer} proves exact steering.

\noindent\textbf{Conventions and notation.}
We take $\N=\{0,1,\ldots\}$ and complements among valid codes.
Norms are Euclidean unless marked $\infty$. A dot denotes time
differentiation. All state coordinates, including those added
in the construction, have arbitrary initial and final values.

\section{Finite certificates on compact boxes}\label{sec:upper}
Our certificates use normal reachability, the existence of
a word with full rank in the durations. For smooth systems on
Euclidean space, Grasse and Sussmann deduce this property for
every pair from global controllability by essentially bounded
measurable inputs, as stated in \cite[Theorem~4, p.~124]{SQ}.

Call a word \emph{regular} at its initial point if the endpoint
map has rank $n$ in the durations. We first show that global
controllability provides a regular word for each pair.
The key is to apply Sard's theorem to a countable family of maps.

Assume $\GC_1(f)$. From a fixed target $y$ follow the fields
$-f(\cdot,1)$ and $-f(\cdot,-1)$ for positive durations.
These backwards words reach every point by time reversal.
For each nonempty list of signs the backwards endpoint map
is smooth on its open domain of existence by smooth
dependence of local flows. If all such maps had rank below $n$ everywhere, their images together with
$\{y\}$ would form a null set. Thus one map $B$ has rank $n$
at some $t$. With the signs and durations in reverse order,
the forward map $F$ satisfies locally
\[
        F(B(t),t)=y,\qquad D_t F=-D_x F\,D B(t).
\]
A composition of local flows is locally invertible with
smooth inverse. Thus $D_x F$ is invertible, so $D_t F$
has rank $n$. Prepending a word from $x$ to $B(t)$ gives
a regular transfer from $x$ to $y$.

Take closed rational boxes $P,Q$ for the two endpoints, a
rational $\rho>0$, and a list of $\ell\ge1$ signs with
rational affine durations positive on $K=[-1,1]^n$.
Write $\Phi(x,w)$ for the resulting endpoint at $w\in K$. The test asks for existence
throughout $P\times K$ and
\begin{equation}\label{eq:local}
 \max_{P\times Q\times K}
       \norm{\Phi(x,w)-y-\rho w}_\infty<\rho .
\end{equation}
For $(x,y)\in P\times Q$, the map
$w\mapsto w-(\Phi(x,w)-y)/\rho$ takes $K$ into itself.
A Brouwer fixed point therefore gives $\Phi(x,w)=y$.
Conversely at a regular transfer use durations $t+\rho Lw$
where $L$ is a right inverse of the duration derivative.
At the given pair the endpoint is $y+\rho w+o(\rho)$,
uniformly in $w$.
Small rational $\rho$, rational perturbations of the affine
durations and sufficiently small boxes containing the pair
in their interiors give \eqref{eq:local} by continuity.

Rescaling piece $i$ of duration $d_i(w)$ to time one gives
the field $d_i(w)f(\cdot,\sigma_i)$. On $[-R,R]^n\times K$
with integer $R>2$, bound the speeds and state Lipschitz
constants in maximum norm by positive integers $M,L_0$,
using absolute monomial estimates. For $N\ge1$ Euler
steps per piece require
\[
 \eta=M3^{\ell L_0}/N<1,\qquad
 \norm{X_j(x,w)}_\infty<R-1
 \quad (0\le j\le \ell N,\ (x,w)\in P\times K)
\]
for the Euler vertices $X_j$, starting at $X_0=x$.
Require \eqref{eq:local} for $X_{\ell N}$ in place of
$\Phi$, with right side $\rho-\eta$.

All these tests, including positivity of the durations, are
strict rational polynomial inequalities on rational boxes.
For each required inequality $p>0$, compute a rational
Lipschitz bound $D$ on $p$ using its partial derivatives. A certificate
supplies a rational grid of mesh $h$ in maximum norm with
$p(v)>Dh$ at every vertex $v$. This suffices by the Lipschitz
bound. Conversely, a positive minimum allows such a grid.

On each Euler step the interpolant moves by at most $M/N$
while in the cube. Its differential residual there is
at most $L_0 M/N$. Hence the error is at most $M(\exp(\ell L_0)-1)/N<\eta$ by Gronwall's
inequality. The vertex bound excludes first exit of the
true path, and a bounded solution continues through the
end of each piece. Conversely, if \eqref{eq:local} holds
with existence throughout, compactness gives $R$ with all
true paths inside radius $R-2$. For large $N$ the same
estimate excludes first exit of the interpolant and $2\eta$
is smaller than the strict slack in \eqref{eq:local}.

It follows by compactness that $\GC_1(f)$ is equivalent to
requiring, for every integer $j\ge1$, a finite list of these
certificates whose box interiors cover $[-j,j]^{2n}$.
To check coverage, divide each axis at all box endpoints
and take one rational point in each product of the resulting
open intervals and singletons inside the large box. Membership
in each box interior is constant on each such product. This
proves the $\Pi^0_2$ bound.

\section{A scalar obstruction at the critical amplitude}\label{sec:height}
We encode \eqref{eq:answer} by a supremum of affine functions
of $C$ with integer coefficients. When this supremum is finite
we obtain a forward invariant set.

\subsection{One fixed list of integer equations}
The set $\Tot$ is $\Pi^0_2$-complete. Membership asks whether
each input admits a finite halting time. For hardness, given
$\forall i\,\exists j\,R(e,i,j)$, compile a program that on $i$
searches for such a $j$ and halts on finding it.

Let $\mathcal J_e$ consist of the $j\in\N$ for which program $e$ halts
on $0,\ldots,j-1$. Thus $0\in \mathcal J_e$ and $\mathcal J_e$ is unbounded
exactly for $e\in\Tot$. The set of triples
\begin{equation}\label{eq:triples}
 \{(m,m-j,\kappa_e): e\in\N,\ j\in \mathcal J_e,\ m\in\Z,\ m\ge j^2+1\}
\end{equation}
is computably enumerable. At stage $t$ range over
$e,j,m\le t$ and allow $t$ steps for each required computation.
By the theorem of Davis, Putnam, Robinson and Matiyasevich
\cite[Theorem~6.4]{DPRM}, each computably enumerable subset
of $\Z^a$ is a projection of the integer zeros of an integer
polynomial. Fix one such polynomial for \eqref{eq:triples}.
By introducing a fresh variable $z$ and equation $z=uv$
for each successive product, we obtain integer polynomials
$P_1,\ldots,P_{N_P}$ of degree at most two. The set
\[
 \mathcal S=\{k\in\Z^d:P_1(k)=\cdots=P_{N_P}(k)=0\}
\]
projects onto \eqref{eq:triples} in its first three
coordinates. We use this one list for all programs.

Fix $e$ and put $\kappa=\kappa_e$. The number
\begin{equation}\label{eq:budget}
 B_e(C)=\sup_{\substack{k\in\mathcal S\\ k_3=\kappa}}
      (k_1 C-k_2)
     =\sup_{\substack{j\in \mathcal J_e,\ m\in\Z\\m\ge j^2+1}}\{j+(C-1)m\}
\end{equation}
is finite for $C<1$, since $j-(1-C)(j^2+1)$ is bounded above.
For $C>1$ take $j=0$ and let $m$ increase. At $C=1$ the
supremum is infinite exactly for $e\in\Tot$.

\subsection{The rotating planes}
We want large positive forcing only near scaled copies of
$k\in\mathcal S$ with $k_3=\kappa$. We first write the
equations in coordinates adapted to this requirement.
Section~\ref{sec:quadratic} gives their realization in
\eqref{eq:family}. Put $\tau=2\pi$,
$I=\{0,\ldots,d,\diamond\}$, $D=d+2$, $x\in\R^I$ and
\[
 R=\sqrt{1+\norm{x}^2},\quad W(t)=(t-6)(7-t),\quad
 Q_j(x)=x_0^2 P_j(x_1/x_0,\ldots,x_d/x_0).
\]
The $Q_j$ are expanded as polynomials, including at $x_0=0$.
Include the further polynomial
\begin{equation}\label{eq:select}
             Q_\diamond(x)=x_3 x_\diamond-x_0^2 .
\end{equation}
We sum $Q_j^2$ over $j=1,\ldots,N_P,\diamond$.
Take $\omega_i=1$ for $i\ne\diamond$ and $\omega_\diamond=\kappa$.
For $i\in I$ use the matrices and vectors
\begin{equation}\label{eq:planes}
 J_i=\begin{pmatrix}0&-1\\ \omega_i^2&0\end{pmatrix},
 \quad E_i=(1,0)^\top,\quad
 \Theta_i(x)=\big(\cos(\omega_i x_i),\,
                 \omega_i^{-1}\sin(\omega_i x_i)\big)^\top .
\end{equation}
We use $E,\Theta$ for the lists of these vectors.

Besides $x$ take scalars $y,r,H$ and planes $z_i\in\R^2$.
The entries of
\[
 p=(u,\theta,b,s,a,v,w),\qquad
 u\in\R^I,\quad v\in(\R^2)^I,\quad \theta,b,s,a,w\in\R ,
\]
are states. Their derivatives will be prescribed in
Section~\ref{sec:driver}. The sole input $U$ enters the
height equation in
\begin{equation}\label{eq:core}
 \begin{aligned}
  \dot x&=u,\quad \dot y=\theta,\quad \dot r=b-s^2,\\
  \dot z_i&=-b z_i+u_iJ_i z_i+a^2 E_i+s v_i,\\
  \dot H&=-bH+P+s^2x_1 U,\\
  P&=-s^2(x_2+1+r^2)-(a-sR^2)^2-w^2\\
   &\quad -a^2\Big(D+(W(x_0)-y^2)^2+\sum_j Q_j(x)^2\Big)
            -s\ip{v}{E}-4\norm{x}^2\norm{v}^2 .
 \end{aligned}
\end{equation}
In \eqref{eq:core} only $J_\diamond$ depends on the program.
The trigonometric functions and $\tau$ enter only the
analysis of the trajectories.

Set $V=\ee^r(H+\ip{z}{\Theta(x)})$. Since
$\dot\Theta_i=-u_i J_i^\top\Theta_i$, the rotation terms
cancel. Using $\dot r-b=-s^2$, we obtain almost everywhere
\begin{equation}\label{eq:identity}
 \begin{aligned}
 \dot V&=-s^2V+\ee^r F,\\
 F&=s^2(x_1U-x_2-1-r^2)-(a-sR^2)^2-w^2-a^2\Delta+L_v,\\
 \Delta&=(W(x_0)-y^2)^2+\sum_j Q_j(x)^2
              +\sum_{i\in I}(1-\cos(\omega_i x_i)),\\
 L_v&=s\ip{v}{\Theta(x)-E}-4\norm{x}^2\norm{v}^2
                   \ \le\ \kappa^2 s^2/16 .
 \end{aligned}
\end{equation}
Indeed $\norm{\partial_{x_i}\Theta_i}\le\omega_i$, so
$\norm{\Theta(x)-E}\le\kappa\norm{x}$. With
$t=\norm{x}\norm v$ we have
$L_v\le\kappa|s|t-4t^2\le\kappa^2 s^2/16$.

\subsection{Recovering the selected integer solutions}
The term $-s^2 V$ in \eqref{eq:identity} limits the attainable
height if the positive forcing is bounded by a constant times
$s^2$. This bound must be uniform in the auxiliary witnesses,
which can be much larger than the entries of \eqref{eq:triples}.

\begin{lemma}\label{lem:barrier}
If $B_e(C)<\infty$, there is a finite $K>0$ such that
$\ee^r F\le K s^2$ at all states whenever $|U|\le C$.
\end{lemma}
\begin{proof}
It suffices to consider $F>0$. At $s=0$ every
term of $F$ is nonpositive. For $s\ne0$ and $F>0$,
\eqref{eq:identity} gives
\begin{equation}\label{eq:force}
 r^2+(a/s-R^2)^2+(a/s)^2\Delta
       < x_1 U-x_2+\kappa^2/16\le (C+1)R+\kappa^2/16 .
\end{equation}
For large $R$ this gives $a/s\ge R^2/2$ and
$\sqrt\Delta=O(R^{-3/2})$, with constants allowed to depend
on $e,C$. Round each $x_i$ to the nearest multiple
$\widehat x_i$ of $\tau/\omega_i$. For
$t_i=\omega_i|x_i-\widehat x_i|\le\pi$ we have
\[
  2t_i/\pi\le 2\sin(t_i/2)=\sqrt{2(1-\cos(\omega_i x_i))}.
\]
Thus $\norm{x-\widehat x}\le(\pi/\sqrt2)\sqrt\Delta
=O(R^{-3/2})$.
Since $|W(x_0)-y^2|\le\sqrt\Delta<1$ for large $R$, we
have $W(x_0)>-1$, so $5<x_0<8$ and $\widehat x_0=\tau$.
Write
\[
             \widehat x=\tau(1,k_1,\ldots,k_d,h/\kappa),
                         \quad k_i,h\in\Z .
\]
Each $Q_j$ has gradient $O(R)$ on the rounding segment.
Thus $Q_j(\widehat x)=O(R^{-1/2})$. The values are
$\tau^2 P_j(k)$ for the ordinary tests and
$\tau^2(k_3 h/\kappa-1)$ for \eqref{eq:select}.
All belong to the fixed discrete group
$(\tau^2/\kappa)\Z$, hence all vanish for sufficiently large
$R$. By \eqref{eq:triples}, $k_3$ is a positive prime.
The identity $k_3 h=\kappa$ gives $k_3=\kappa$ and $h=1$.

Since $k_1>0$ and $|U|\le C$, on this region
\[
          x_1U-x_2\le \tau B_e(C)+O(R^{-3/2}).
\]
For bounded $R$ the same quantity is bounded above directly.
By \eqref{eq:force} and \eqref{eq:identity}, both $|r|$ and
$F/s^2$ are bounded on $F>0$, and so is $\ee^r F/s^2$.
\end{proof}

Integration of \eqref{eq:identity} now gives
\[
 V(t)-K\le (V(0)-K)\exp\!\left(-\int_0^t s(\sigma)^2\,\dd\sigma\right).
\]
Consequently $\{V\le K\}$ is invariant for all measurable
inputs of the stated bound. It contains zero in its interior
and excludes large positive values on the $H$-axis.

\section{Prescribing velocities with one actuator}\label{sec:driver}
To exploit \eqref{eq:budget} we need to set the state $p$
in \eqref{eq:core} and keep it fixed. For now we allow
$U\in[-C,C]$. We need continuous dependence on the desired
increments for the final use of Brouwer's theorem.

\subsection{A periodic linear equation}
Choose $M$ even and large enough for the entries of $p$ and
the additional coordinates specified in Section~\ref{sec:quadratic}.
Put $N=M+2$ and define $c_j$ by
\[
 t^N+\sum_{j=0}^{N-1} c_j t^j=\prod_{j=1}^{N/2}(t^2+j^2).
\]
Write $D_c(q)=\sum_{j=0}^{N-1}c_j q_j$ and $q_*=q_{N-1}$.
Use the first $\dim p$ entries of $\nu\in\R^M$ as a block
$\nu_p$ in the order of $p$. Our equations for
$q\in\R^N$, $\nu$ and $p$ are
\begin{equation}\label{eq:driver}
 \begin{aligned}
 \dot q_j&=q_{j+1}\quad(0\le j<N-1),\qquad
                         \dot q_*=U-D_c(q),\\
 \dot\nu_i&= A_i q_{i+1}^2-B_i q_1^2\quad(1\le i\le M),
                        \qquad \dot p=\nu_p .
 \end{aligned}
\end{equation}
To choose the integer coefficients $A_i,B_i$, let
$\phi(t)=t^N(1-t)^N$ on $[0,1]$ and put
$I_j=\int_0^1(\phi^{(j)}(t))^2\,\dd t$ for $1\le j<N$.
Since the $I_j$ are positive rationals, we may choose
coprime positive integers $A_i,B_i$ satisfying
\begin{equation}\label{eq:ratios}
 \frac{B_i}{A_i}=\frac{I_{i+1}}{I_1}
              \frac{\sum_{\ell=1}^{M+1} \ell^{2i}}{M+1}.
\end{equation}

For $|\mu|<C$ put $q^\mu=(\mu/c_0,0,\ldots,0)$.
We call $q=q^\mu$, $\nu=p=0$ \emph{rest at $\mu$}.
At $q=q^\mu$ with $U=\mu$ we have $\dot q=\dot\nu=0$.
In what follows a continuous family of inputs on a compact
parameter space has a common finite duration and depends
continuously on the parameter in $L^1$. Until the final
conversion to two values, these inputs are piecewise continuous
on a common finite partition.

\subsection{Two kinds of increments}
We call an input that takes $q$ from $q^\mu$ back to
$q^\mu$ a pulse. We want to prescribe $\int\dot\nu$ and then,
with $\int\dot\nu=0$, to prescribe $\int\nu$ so as to change $p$.

\begin{lemma}\label{lem:pulse}
Starting with $\nu=0$, for every sufficiently small
$\beta\in\R^M$ a pulse can give either
\[
 \text{\rm(i)}\quad \nu_{\rm end}=\beta,\qquad\text{or}\qquad
 \text{\rm(ii)}\quad \nu_{\rm end}=0,\quad
                         \int\nu(t)\,\dd t=\beta .
\]
Each choice has a fixed duration and is continuous in $\beta$.
Throughout each pulse,
\[
 \norm{\nu}=O(\norm{\beta}),\qquad
 \norm{q-q^\mu}+|U-\mu|=O(\sqrt{\norm{\beta}}).
\]
The bounds and the smallness condition are uniform on compact
subintervals of $(-C,C)$.
\end{lemma}
\begin{proof}
\textbf{(i)} On $[0,1/\ell]$ prescribe
$q_0=\mu/c_0+\delta\phi(\ell t)$ and its successive derivatives
$q_j=q_0^{(j)}$. Since $\phi$ and its first $N-1$ derivatives
vanish at both ends, $U=q_0^{(N)}+D_c(q)$ is a pulse. For
$1\le j<N$ we have
$\int_0^{1/\ell}q_j^2\,\dd t=\delta^2\ell^{2j-1} I_j$.
Thus the increment of $\nu$ is $\delta^2\ell V_\ell$, where
\[
 (V_\ell)_i=A_i I_{i+1}\ell^{2i}-B_i I_1,\qquad 1\le\ell\le M+1 .
\]
By \eqref{eq:ratios}, $\sum_\ell V_\ell=0$. If we adjoin a
row of ones, elementary row operations yield a Vandermonde
matrix at the distinct nodes $\ell^2$. Thus the original
matrix has rank $M$. A fixed linear right inverse gives
coefficients $a_\ell$ for $\beta$. Setting
$t_\ell=a_\ell-\min_j a_j$ gives continuous nonnegative
coefficients with $\sum_\ell t_\ell V_\ell=\beta$ and
$t_\ell=O(\norm{\beta})$.
We concatenate the pulses with $\delta=\sqrt{t_\ell/\ell}$,
retaining the intervals with $\delta=0$. The derivatives of
each fixed $\phi(\ell t)$ are bounded, so the stated estimates
follow from \eqref{eq:driver}. In particular $|U|\le C$
for sufficiently small $\beta$.

\noindent\textbf{(ii)} We apply (i) for the successive increments
$\beta,-\beta$. We follow this path of duration $T$ by its
reflection $q_j(T+t)=(-1)^j q_j(T-t)$ for $0\le t\le T$.
The operator $q_0\mapsto U$ has only even derivatives, so
$U(T+t)=U(T-t)$ almost everywhere. The squares in
\eqref{eq:driver} are symmetric and $\int_0^T\dot\nu=0$.
Thus $\nu(T+t)=-\nu(T-t)$, with $\nu(2T)=0$ and
$\int_0^{2T}\nu=0$. We now insert one unit of time with
$U=\mu$ just after the first increment, when $q=q^\mu$
and $\nu=\beta$. This adds exactly $\beta$ to the integral
and leaves all later values of $q,\nu$ unchanged apart
from the time shift.
\end{proof}

\subsection{Endpoints and changes of equilibrium}
We will need arbitrary endpoints in \eqref{eq:driver} as well as
small moves along the line of equilibria.

\begin{lemma}\label{lem:front}
Any continuous family of pairs of triples $(q,\nu,p)$ on
a compact parameter space can be joined by a continuous
family of inputs in $[-C,C]$. From rest at $\mu$ to rest at
$\mu+\delta$ in a compact subinterval of $(-C,C)$ the time
can be bounded independently of small $\delta$, with
\begin{equation}\label{eq:shift}
 \norm{q-q^\mu}+|U-\mu|=O(|\delta|),\qquad
                 \norm{\nu}+\norm p=O(\delta^2).
\end{equation}
\end{lemma}
\begin{proof}
Write the chain as $\dot q=Lq+e_N U$. Its eigenvalues
$\pm\mathrm i j$, $1\le j\le N/2$, are distinct,
so $\ee^{\tau L}=\mathrm{Id}$. For $U=\mu+\xi$ we have
\[
 q(\tau)-q(0)=\int_0^\tau \ee^{(\tau-t)L}e_N\xi(t)\,\dd t
\]
by subtracting the equilibrium $q^\mu$.
On step functions this map is onto. An annihilating covector
would vanish on the continuous kernel at every time, hence on
$L^j e_N$ for $0\le j<N$ by differentiation at $\tau$.
These vectors span since the first nonzero entry of $L^j e_N$
is a one in position $N-j$, counting from one.
Fixed step functions with basis images now give a linear
choice of $\xi$ with $\norm{\xi}_\infty$ bounded by a
constant times the requested increment. For a bounded set
of increments we can subdivide each into the same number
of equal parts, one period per part, to keep $|U|\le C$.

For general endpoints take $\mu=0$. Choose a first chain
path from the given $q$ to $q^0$ and a last one from $q^0$
to the desired $q$. Integrating $\nu,p$ forwards on the
first and backwards on the last leaves two specified pairs
at $q^0$. By Lemma~\ref{lem:pulse}(i) we can bring the
first $\nu$ to zero and later take zero to the second $\nu$.
Indeed, increments of $\nu$ are independent of its initial
value. After computing the changes of $p$ along these two
paths, we use Lemma~\ref{lem:pulse}(ii) between them to
supply the remaining change of $p$. We set the unused
components of the prescribed integral to zero. At each stage compactness
allows a fixed subdivision into small increments. All
choices therefore depend continuously on the parameters.

For \eqref{eq:shift} first change the chain by
$q^{\mu+\delta}-q^\mu$ in one period. The components $q_j$,
$j\ge1$, are $O(|\delta|)$ throughout, giving
$\nu,p=O(\delta^2)$. At the new equilibrium correct $\nu$ by
Lemma~\ref{lem:pulse}(i) and then $p$ by (ii). Both corrections
require increments of order $\delta^2$, giving \eqref{eq:shift}.
\end{proof}

\section{Realization by an integer quadratic drift}\label{sec:quadratic}
We translate $H$ twice. The first translation leaves $U$
only in $\dot q_*$. The second reduces the degree while
allowing arbitrary endpoint values for the new states.

Put $S=s^2 x_1$ and $H=H_0+q_* S$. By \eqref{eq:driver} the
height equation becomes
\begin{equation}\label{eq:translated}
 \dot H_0=-bH_0+P_0,\qquad
 P_0=P+D_c(q)S-q_*(bS+2s\nu_s x_1+s^2u_1),
\end{equation}
where $\nu_s=\dot s$. Let $\lambda=(x,y,s,r)$, with weight two
on $r$ and one on all other entries. Let $\cL$ consist of all
nonconstant monomials in $\lambda$ of weight at most four.
Take $M$ to be the smallest even integer at least
$3D+5+|\cL|$. The list $p$ has $3D+5$ entries.
If necessary append one more, with its own component of
$\nu_p$ and no other effect. Thus
$\nu=(\nu_p,(\eta_A)_{A\in\cL})$ has dimension $M$.
Fix the order displayed for $\lambda$ and order the
monomials by decreasing weight, breaking ties lexicographically.

\begin{construction}\label{con:lift}
Introduce a scalar $h$ and states $\rho_A$ for $A\in\cL$, with
\begin{equation}\label{eq:shear}
                   H_0=h+\sum_{A\in\cL}\rho_A A .
\end{equation}
Initially write $P_0=\sum_{A\in\cL\cup\{1\}} T_A A$.
In each expanded term of $P$ put all factors from $p$
in the coefficient, including any $s$. The remaining monomial
in $x,y,r$ has weight at most four.
For the four other terms in \eqref{eq:translated} use
\[
 \begin{array}{c|rrrr}
 T_A&D_c(q)s&-q_*b&-2q_*\nu_s&-q_*u_1\\
 A&s x_1&s^2 x_1&s x_1&s^2
 \end{array}
\]
with like contributions added. For each $A\in\cL$ in the
chosen order, use the current coefficient $T_A$ to set
\begin{equation}\label{eq:lift}
             \dot\rho_A=-b\rho_A+T_A+\eta_A .
\end{equation}
Distribute $-\eta_A A-\rho_A\dot A$ among lower weights by
the following updates.
\begin{itemize}
\item For the first factor $\lambda_i$ of $A$ in the fixed
order, add $-\eta_A\lambda_i$ to $T_{A/\lambda_i}$.
\item For every occurrence of $\lambda_i$ in $A$, add
$-\rho_A\zeta_i$ to $T_{A/\lambda_i}$, where
$\zeta=(u,\theta,\nu_s,b)$ is the linear part of $\dot\lambda$.
For every occurrence of $r$ add also $\rho_A s$ to
$T_{sA/r}$, since $\dot r=b-s^2$.
\end{itemize}
Finish with $\dot h=-bh+T_1$. Keep \eqref{eq:driver} and
the equations for $x,y,r,z$ in \eqref{eq:core}. Place $q_*$
last in the state.
\end{construction}

Each initial coefficient has degree at most two and vanishes
at zero. The updates preserve these properties and go to
lower weights, since replacing $r$ by $s$ lowers weight by one.
By \eqref{eq:lift},
\[
 (\dd/\dd t+b)(\rho_A A)=T_A A+\eta_A A+\rho_A\dot A .
\]
The updates contribute exactly $-\eta_A A-\rho_A\dot A$
at the lower weights, with multiplicity for repeated factors.
Summing gives \eqref{eq:translated}. The map
$h\mapsto H=h+\sum_A\rho_A A+q_*S$ is a polynomial
translation for each choice of the other coordinates.
Hence \eqref{eq:core} holds on the entire state space.

The blocks $(x,y,r,z,h)$, $(p,\rho)$, $\nu$ and $q$ have
dimensions $3D+3,M,M,M+2$. Thus $n=3D+3M+5$.
The drift has integer coefficients and vanishes at zero.
The only term depending on $e$ is
$\kappa_e^2 u_\diamond z_{\diamond,1}$ in the equation for
$z_{\diamond,2}$. Neither the coefficient updates nor
\eqref{eq:driver} use the plane equations.
This gives \eqref{eq:family}. The family of tables is decidable
by checking the fixed entries and testing for a prime square
at the distinguished entry.

For any locally essentially bounded measurable input solve
first the linear chain, then integrate for $\nu,p,x,y,r$.
The equations for $z,H$ are linear inhomogeneous, and the
equations \eqref{eq:lift} are triangular in decreasing weight.
Each stage has bounded coefficients and forcing on any finite
interval once its predecessors are known. This proves existence
and uniqueness on that interval from either endpoint.

Write $Z=(x,y,r,z,H)$. The equations for $Z,q,\nu,p$ are
independent of $\rho$. At $p=\nu_p=0$ all initial coefficients
$T_A$ and all updates involving $\rho_A$ vanish. Thus
\begin{equation}\label{eq:rest}
 p=\nu_p=0\quad\Longrightarrow\quad
       \dot Z=0,\qquad \dot\rho=T(\lambda)\eta
\end{equation}
for a unit triangular matrix $T(\lambda)$, since each
$\eta_A$ occurs with coefficient one in \eqref{eq:lift} and
otherwise only at lower weights.

\section{Exact transfers using the two values}\label{sec:steer}
Assume $B_e(C)=+\infty$ for the system \eqref{eq:family}
just constructed. We first steer with $|U|\le C$, allowing
small errors. Uniform approximation over a box of targets
will give exact arrival after switching to $-C,C$.

\subsection{Uniform limits at rest}
We use coordinates $(Z,\rho,q,\nu,p)$. Take continuous
families of initial and terminal states on a common compact
parameter space. A \emph{limiting transfer} means uniform
approximation of the targets from the given initial states
by continuous input families as in Section~\ref{sec:driver}.
The common duration may depend on the tolerance. Between
states at rest our approximations will achieve the terminal
$(q,\nu,p)$ exactly.

Limiting transfers compose. First fix an approximation for
the second transfer with error below half the tolerance.
On bounded neighborhoods of its trajectories the vector
field is uniformly Lipschitz in state and input for $|U|\le C$.
Thus Gronwall's inequality gives continuous dependence on
the initial state and the input in $L^1$ over the fixed
duration. By compactness we can choose one tolerance for
the intermediate states and approximate the first transfer
to that accuracy. This also works with $\rho$ omitted, by
\eqref{eq:core} and \eqref{eq:driver}.

\begin{lemma}\label{lem:free}
At rest at $\mu$, $|\mu|<C$, arbitrary changes of $\rho$
with $Z$ fixed are limiting transfers from rest to rest.
We can also change from rest at $\mu$ to rest at $\mu'$ for
any $|\mu'|<C$ with $Z,\rho$ fixed.
\end{lemma}
\begin{proof}
For a bounded continuous vector $d_\rho$ and small $\epsilon>0$,
prepare $\nu_p=0$, $\eta=\epsilon d_\rho$ by
Lemma~\ref{lem:pulse}(i), then correct $p$ to zero by (ii).
The constant offset in $\eta$ has no effect on $\nu_p$ or
its integral. During preparation $\nu,p=O(\epsilon)$ for
bounded time. On compact neighborhoods, uniformly for
$|U|\le C$, \eqref{eq:rest} and polynomial dependence give
\[
              \norm{\dot Z}+\norm{\dot\rho}
              \le K'(\norm p+\norm\nu).
\]
The chain $q$ stays bounded by Lemma~\ref{lem:pulse}. Thus
$Z,\rho$ change by $O(\epsilon)$ up to first exit, excluding
exit for small $\epsilon$.
Now hold $U=\mu$ for $1/\epsilon$. The triple $q,\nu,p$
stays constant. By \eqref{eq:rest}, $Z$ stays fixed and
$\rho$ gains $T(\lambda)d_\rho$ at the prepared point.
We restore $\nu$ and then $p$ to zero with the same pulse
estimates. For any prescribed change $\Delta\rho$, take
$d_\rho=T(\lambda_{\rm in})^{-1}\Delta\rho$. This is
continuous in the data, and the prepared $\lambda$ tends
uniformly to $\lambda_{\rm in}$.

For the second assertion divide the segment of means into
$J$ equal steps of size $\delta=(\mu'-\mu)/J$.
By \eqref{eq:shift} and \eqref{eq:rest} the change of
$Z,\rho$ on each step is $O(\delta^2)$, uniformly up to
first exit from a compact neighborhood. The sum tends to
zero and excludes exit for large $J$.
\end{proof}

Consequently we can first construct transfers from rest to
rest in $Z$ alone. At each fixed accuracy, the actual terminal
values of $\rho$ form a continuous family on the compact
parameter space. We then apply Lemma~\ref{lem:free} at rest,
to set $\rho$ within the requested tolerance while changing
$Z$ by arbitrarily little. This order of choices requires no
uniform bound on $\rho$ as the accuracy increases.

\subsection{Moving the base and adjusting the height}
To steer $Z$ we may use $V$ in place of $H$, since
$H=\ee^{-r}V-\ip{z}{\Theta(x)}$. At rest at $\mu$ we apply
Lemma~\ref{lem:pulse}(ii) with integral $(p_\epsilon,0)$ to
set $p=p_\epsilon=O(\epsilon)$, ending at $q=q^\mu$, $\nu=0$.
Then $p$ stays constant as long as $U=\mu$. After this hold
the opposite increment returns us to rest. During each pulse
the length is fixed and $p=O(\epsilon)$, so \eqref{eq:core}
gives an $O(\epsilon)$ change of $Z$ on compact data.

For transport, set $(u,\theta,b)=\epsilon(d_x,d_y,d_r)$
and all other entries of $p$ to zero. The hold of length
$1/\epsilon$ gives the limiting operation
\begin{equation}\label{eq:transport}
 \begin{aligned}
 (x,y,r)&\longmapsto(x+d_x,y+d_y,r+d_r),\\
 z_i&\longmapsto \ee^{-d_r}\exp((d_x)_i J_i)z_i,\qquad
 V\longmapsto V .
 \end{aligned}
\end{equation}
Indeed $s=F=0$ during this hold, and the matrices in the
plane equations are constant. Opposite increments give the
inverse of \eqref{eq:transport}.

For a change of height set $u=\theta=0$, leave the
possible unused entry at zero and take
\[
        s=\epsilon,\qquad b=\epsilon^2,\qquad
            (a,v,w)=\epsilon(\alpha,\beta,\delta).
\]
During a hold of length $1/\epsilon^2$ the variables $x,y,r$
are constant. In time scaled by $\epsilon^2$ the equations
on $[0,1]$ are
\begin{equation}\label{eq:hold}
 z'=-z+\alpha^2 E+\beta,\qquad V'=-V+\ee^r F_\mu ,
\end{equation}
where $F_\mu$ is $F$ from \eqref{eq:identity} at
$(U,s,a,v,w)=(\mu,1,\alpha,\beta,\delta)$.
Indeed $b-s^2=0$ and $F=\epsilon^2 F_\mu$ during this hold.
The maps of \eqref{eq:transport} and \eqref{eq:hold} at
rescaled time one are continuous in the initial state and
parameters and independent of $\epsilon$. Consequently the
preparation errors vanish uniformly on compact data, even
for these long holds.

At $r=0$ use two cases of \eqref{eq:hold}.
\begin{itemize}
\item For $k\in\mathcal S$ with $k_3=\kappa$, take
$x=\tau(1,k,1/\kappa)$ and $y=\sqrt{W(\tau)}$,
which is real since $6<\tau<7$. We have $Q_\diamond=0$,
$\omega_i x_i\in\tau\Z$ for every $i$, and $\Delta=0$.
With $\alpha=R^2$, $\beta=0$, $\delta=0$ the forcing is
\begin{equation}\label{eq:gain}
                  G=\tau(k_1\mu-k_2)-1 .
\end{equation}
\item At $x=0$, $y=0$, take $\alpha=0$. Since $\Theta=E$
and $R=1$, the equations become
\begin{equation}\label{eq:reset}
                   z'=-z+\beta,\qquad V'=-V-2-\delta^2 .
\end{equation}
\end{itemize}

We now construct a limiting transfer between arbitrary
continuous families at rest at $\mu=0$ on a common compact
parameter space. Inverting
\eqref{eq:transport} on the terminal data gives the required
$(z_*,V_*)$ at $x=y=r=0$ just before the last transport.
Starting at the initial data, we change the mean to $\mu$
by Lemma~\ref{lem:free}. We then transport to the point of
\eqref{eq:gain} with $r=0$, hold there for one rescaled
time unit and transport back to $x=y=r=0$.
With $\sigma=\exp(-1)$ this gives
\[
       V_{\rm mid}=\sigma V_{\rm in}+(1-\sigma)G
\]
and a continuous family $z_{\rm mid}$.
We can choose a single solution and a single $|\mu|<C$ so
that $\sigma V_{\rm mid}-2(1-\sigma)>V_*$ throughout the
family. Indeed $V_{\rm in}$ and $V_*$ are bounded, whereas
\eqref{eq:budget} allows arbitrarily large $k_1C-k_2$.
After choosing $k$, take $0<C-\mu<\min(C,1/k_1)$.
Then $G>\tau(k_1 C-k_2-1)-1$. Both choices precede the
pulse limits. In particular we need no uniform pulse
radius as $\mu$ approaches $C$.

At rescaled time one in \eqref{eq:reset}, we obtain
$\sigma z_{\rm mid}+(1-\sigma)\beta$ and
$\sigma V_{\rm mid}-(1-\sigma)(2+\delta^2)$.
We therefore choose
\[
 \beta=\frac{z_*-\sigma z_{\rm mid}}{1-\sigma},\qquad
 \delta=\sqrt{\frac{\sigma V_{\rm mid}-V_*}{1-\sigma}-2}.
\]
This gives $z_*,V_*$ in the limit, continuously in the data.
The last transport, the return to mean zero and the correction
of $\rho$ give the desired limiting transfer.

\subsection{From uniform approximation to a finite word}
Fix any initial state and target $Q$ in the original
coordinates \eqref{eq:family}. For $Y\in Q+[-1,1]^n$,
Lemma~\ref{lem:front} provides paths for $(q,\nu,p)$ from
the initial triple to rest at $\mu=0$ and from rest at
$\mu=0$ to the triple at $Y$. Integrating
the full system forward on the first path and backwards
from $Y$ on the last gives two continuous families at rest
by completeness in both directions. Composing with the
limiting transfer between them and undoing the coordinate
changes gives a continuous input family $U_Y$ of common
duration $T$. Its trajectories $X_Y$ from the given initial
state satisfy $\norm{X_Y(T)-Y}_\infty<1/3$.

Divide $[0,T]$ into equal intervals of length $h=T/N'$.
On each interval with average $\bar U_Y$ use $C$ for the
fraction $(1+\bar U_Y/C)/2$ and $-C$ for the rest.
Write $\widetilde U_Y,\widetilde X_Y$ for the resulting input
and solution. The integral of $\widetilde U_Y-U_Y$
from $0$ to $t$ vanishes at each subdivision point and
has absolute value at most $2Ch$ elsewhere.
All the $X_Y$ lie in a compact cube for this fixed
approximation. Enlarge the cube by one and let $L$ be a
Lipschitz constant there for the drift in maximum norm.
By the additive form \eqref{eq:family},
$d(t)=\norm{\widetilde X_Y(t)-X_Y(t)}_\infty$ satisfies
\[
 d(t)\le 2Ch+L\int_0^t d(s)\,\dd s,\qquad
 d(t)\le 2Ch\ee^{LT}
\]
up to first exit. For large $N'$ the last bound is below
$1/3$ uniformly and excludes exit.

Each interval average depends continuously on $Y$ by
$L^1$ continuity. Hence the durations and the terminal
map $A(Y)=\widetilde X_Y(T)$ are continuous even at zero
durations, which can be omitted. Since
$\norm{A(Y)-Y}_\infty<2/3$,
the map $Y\mapsto Q+Y-A(Y)$ takes the cube into itself.
A Brouwer fixed point gives $A(Y)=Q$ with a finite word.

\begin{proof}[Conclusion of Theorem~\ref{th:main}]
We have proved $\GC_C(f_e)$ whenever $B_e(C)=+\infty$.
For finite $B_e(C)$ the invariant set from Lemma~\ref{lem:barrier}
pulls back under the change of height and prevents global
controllability. Thus \eqref{eq:answer} follows from
\eqref{eq:budget}. The integer list representing
\eqref{eq:triples} is finite. With its coefficients built in,
$e\mapsto f_e$ is computable by \eqref{eq:family}. Thus
$\Tot$ reduces to $\GC_1$ on this decidable family.
Section~\ref{sec:upper} proves membership for
\eqref{eq:system}. Taking complements gives the other
classification.
\end{proof}

\end{document}